%% file: main.tex
\documentclass[11pt,letterpaper]{article}
\usepackage[hmargin=72bp,vmargin=72bp]{geometry}
\usepackage{amsmath,amsthm}
\makeatletter
\providecommand{\IfClassLoadedTF}{\@ifclassloaded}
\makeatother
\IfFileExists{latexml.sty}{\usepackage{latexml}}{\newif\iflatexml}
\iflatexml\else%

\newtheoremstyle{statementstyle}{0pt}{0pt}{\normalfont}{}{}{}{\newline}{%
\Heading{\thmname{#1}\thmnumber{~#2}}{\thmnote{#3}}}
\NewCommandCopy{\Declare}{\newtheorem}
\RenewDocumentCommand{\newtheorem}{s m}{%
  \theoremstyle{statementstyle}
  \AddToHook{env/#2/before}{
  \begin{statementframe}}
    \AddToHook{env/#2/after}{
  \end{statementframe}}
  \IfBooleanTF{#1}{\Declare*{#2}}{\Declare{#2}}%
}
\fi
\input{metadata}
\input{preamble}

\newcommand{\CorrespondingAuthor}{\href{mailto:\PaperEmail}{\PaperAuthor}}
\iflatexml\else%
\usepackage{fix-cm}
\usepackage[T1]{fontenc}
\usepackage{tgpagella}
\usepackage[scale=0.94]{FiraSans}
\usepackage[scale=0.94]{FiraMono}
\usepackage{libertinust1math}
\usepackage[stretch=35]{microtype}
\usepackage{ragged2e}
\newcommand{\HeadingEmphasis}{\sffamily\bfseries}
\AddToHook{begindocument/end}{%
  \fontdimen3\font=1.5\fontdimen3
  \fontdimen4\font=1.5\fontdimen4
}
\AtBeginDocument{%
  \let\Normal\normalsize
  \renewcommand{\normalsize}{\Normal\fontsize{12bp}{16bp}\selectfont}
  \normalsize
  \justifying{}
  \setlength{\emergencystretch}{2em}
  \setlength{\parindent}{15bp}
}

\usepackage{mdframed}
\newlength{\RuleWidth}
\newlength{\StatementInset}
\newcounter{statementnumber}[section]
\renewcommand{\thestatementnumber}{\thesection.\arabic{statementnumber}}
\makeatletter
\newcommand{\AfterHeading}{\@afterindentfalse\@afterheading}
\makeatother
\newmdenv[
  leftline=true,rightline=false,topline=false,bottomline=false,
  linecolor=accent,linewidth=\RuleWidth,
  innerleftmargin=\dimexpr\StatementInset-\RuleWidth\relax,
  innerrightmargin=0pt,innertopmargin=0pt,innerbottommargin=0pt,
  skipabove=12bp,skipbelow=12bp
]{statementframe}
\newcommand{\Heading}[2]{%
  {\sffamily\fontsize{14bp}{20bp}\selectfont
    {\bfseries\color{accent}#1}\hspace{9.1bp}%
  \HeadingEmphasis{}#2}%
}

\renewenvironment{proof}[1][\proofname]{%
  \par\addvspace{12bp}
  \pushQED{\qed}%
  \noindent{\sffamily\bfseries\color{accent}#1.}\par\nobreak%
  \AfterHeading%
}{%
  \popQED\par\addvspace{12bp}
}
\newenvironment{statementblock}[3]{%
  \begin{statementframe}
    \refstepcounter{statementnumber}\label{thm:#2}
    \noindent\hypertarget{result:#2}{}%
    \bookmark[rellevel=1,keeplevel,dest=result:#2]
    {#1 \thestatementnumber\space #3}%
    \Heading{#1~\thestatementnumber}{#3}\par
    \nobreak\vspace{4bp}%
    \AfterHeading%
  }{%
  \end{statementframe}%
}

\newenvironment{namedproof}[3]{%
  \par\addvspace{12bp}
  \pushQED{\qed}
  \noindent\hypertarget{proof:#2}{}\label{proof:#2}%
  {\sffamily\bfseries\hyperlink{result:#2}{#3 of
  #1~\ref*{thm:#2}}.}\par\nobreak%
  \AfterHeading%
}{%
  \popQED\par\addvspace{12bp}
}

\usepackage{xcolor,titlesec,fancyhdr}
\usepackage{tikz}
\usepackage[labelfont=bf]{caption}
\usepackage{xurl}
\usepackage{hyperref}
\usepackage{bookmark}
\definecolor{accent}{HTML}{00605A}
\definecolor{secondaryink}{HTML}{525252}
\definecolor{ink}{HTML}{171717}
\hypersetup{pdftitle={\PaperTitle},pdfauthor={\PaperAuthor},
  pdfdisplaydoctitle=true,pdflang=en-US,colorlinks,allcolors=accent,
bookmarksnumbered=true}
\newcommand{\Running}{%
  \ifnum\PreviousTotalPages<8\relax\else
  \ifnum\value{page}>1\relax
  {\sffamily\fontsize{10bp}{14bp}\selectfont\color{secondaryink}%
    \sbox{0}{\FirstMark{2e-left}}%
  \ifdim\wd0>\linewidth\relax Section~\thesection\else\usebox{0}\fi}%
  \fi
  \fi
}
\let\FootnoteSize\footnotesize
\renewcommand{\footnotesize}{\FootnoteSize\fontsize{10bp}{14bp}\selectfont}
\renewcommand{\footnoterule}{%
  \kern-8bp
  {\color{secondaryink}\hrule width 72bp height 0.5bp}%
  \kern\dimexpr8bp-0.5bp\relax
}
\titlespacing*{\section}{0pt}{20bp}{8bp}
\titlespacing*{\subsection}{0pt}{20bp}{8bp}
\titlespacing*{\subsubsection}{0pt}{20bp}{8bp}

\titleformat{\section}
{\sffamily\fontsize{16bp}{20bp}\selectfont\bfseries\raggedright}
{\color{accent}\thesection}{10.4bp}{}
\titleformat{\subsection}
{\sffamily\fontsize{14bp}{20bp}\selectfont\bfseries\raggedright}
{\thesubsection}{9.1bp}{}
\titleformat{\subsubsection}
{\sffamily\fontsize{12bp}{16bp}\selectfont\bfseries\raggedright}
{\thesubsubsection}{7.8bp}{}
\newcommand{\Leaf}{%
  \pgfpathmoveto{\pgfpointxy{0.02}{0.02}}
  \pgfpathquadraticcurveto{\pgfpointxy{0.98}{0.02}}{\pgfpointxy{0.98}{0.98}}
  \pgfpathquadraticcurveto{\pgfpointxy{0.02}{0.98}}{\pgfpointxy{0.02}{0.02}}
  \pgfusepath{fill}
}
\newcommand{\Corner}{%
  \begin{tikzpicture}[x=0.2\Side,y=-0.2\Side]
    \foreach \i in {0,...,4}{
      \foreach \j in {0,...,4}{
        \ifnum\numexpr\i+\j\relax<5
        \pgfmathtruncatemacro{\tone}{100-13*(\i+\j)}
        \begin{scope}[shift={(-1-\i,\j)},
          rotate around={90*(\i+\j):(0.5,0.5)},color=accent!\tone]
          \Leaf
        \end{scope}
        \fi
      }
    }
  \end{tikzpicture}%
}
\newlength{\Side}
\newlength{\Bloom}
\newcommand{\Divider}{%
  \noindent\makebox[\linewidth][s]{%
    \color{accent}\leaders\hrule height 0.75bp\hfill
    \kern8bp
    \raisebox{\dimexpr(0.75bp-\height)/2\relax}[0pt][0pt]{%
      \begin{tikzpicture}[x=0.35355\Bloom,y=0.35355\Bloom]
        \foreach \angle in {45,135,225,315}{
          \begin{scope}[rotate=\angle]
            \Leaf
          \end{scope}
        }
      \end{tikzpicture}%
    }%
    \kern8bp
    \leaders\hrule height 0.75bp\hfill
  }\par
}
\newcommand{\Byline}[2]{%
  \par\addvspace{20bp}
  {\fontsize{13bp}{20bp}\selectfont
  {\color{accent}\bfseries#1}, #2\par}
}
\renewcommand{\maketitle}{%
  \begingroup
  \sffamily\raggedright{}
  {\fontsize{12bp}{16bp}\selectfont\color{secondaryink}\PaperDate%
    \ifdim\Side>0pt\relax
    \hfill
    \raisebox{\dimexpr\fontcharht\font`0-\height\relax}[0pt][0pt]{%
    \Corner}%
    \fi
  \par}
  \addvspace{8bp}
  {\fontsize{22bp}{28bp}\selectfont\bfseries
    \ifdim\Side>0pt\relax
    \addtolength{\linewidth}{-\dimexpr\Side+8bp\relax}
    \setlength{\hsize}{\linewidth}
    \fi
    \setlength{\rightskip}{0pt plus \linewidth}
    \setlength{\parfillskip}{0pt}
  \PaperTitle\par}
  \Byline{\CorrespondingAuthor}
  {\PaperDepartment, \PaperUniversity}
  \endgroup
}
\renewenvironment{abstract}{%
  \par\addvspace{20bp}
  \pdfbookmark[1]{\abstractname}{abstract}
  \noindent{\sffamily
    \fontsize{16bp}{20bp}\selectfont\bfseries
  \color{accent}\abstractname\par}
  \nobreak\vspace{4bp}
  \setlength{\parindent}{0pt}
  \setlength{\parskip}{8bp}
  \ignorespaces%
}{%
  \par\nobreak\vspace{12bp}
  \setlength{\parskip}{0pt}
  \nointerlineskip\Divider%
}
\fi
\iflatexml%
\usepackage{amssymb}
\usepackage{xcolor}
\definecolor{accent}{HTML}{00605A}
\usepackage{hyperref}
\title{\PaperTitle}
\author{\CorrespondingAuthor\\\PaperDepartment, \PaperUniversity}
\date{\PaperDate}

\theoremstyle{definition}

\newenvironment{statementblock}[3]{%
  \begin{#1}[#3]\label{thm:#2}%
    \def\End{
  \end{#1}}%
}{\End}

\fi
\begin{document}
\iflatexml\else%
\raggedbottom{}
\color{ink}
\fi

\maketitle
\begin{abstract}
  \input{abstract}
\end{abstract}

\input{manuscript}
\raggedright{}
\bibliographystyle{alphaurl}
\bibliography{references}
\end{document}

%% file: metadata.tex
\newcommand{\PaperTitle}{The sharp cost of making matrices commute}
\newcommand{\PaperAuthor}{Karan Tandon}
\newcommand{\PaperDepartment}{Department of Computer Science}
\newcommand{\PaperUniversity}{Princeton University}
\newcommand{\PaperEmail}{kt4454@cs.princeton.edu}
\newcommand{\PaperDate}{1 January 2027}

%% file: preamble.tex
\usepackage{amsmath,amssymb}

%% file: abstract.tex
If the commutators of a fixed number of Hermitian contractions
have normalized Hilbert--Schmidt norm at most $\delta$, how close
are the matrices to a commuting tuple? For three or more matrices
the sharp order is $\sqrt{\delta\log(2/\delta)}$, uniformly in
the dimension. The same order holds for two or more unitaries.
Random orthogonalization gives the upper bound. A winding
obstruction at many scales forces the logarithm. In particular
we determine the smallest average squared spread of an arbitrary
orthonormal basis in position and Fourier coordinates on a
finite cycle.

%% file: manuscript.tex
\section{Can one basis work for every matrix?}

Modulate a vector by successive roots of unity and shift it
one place. Reversing the order costs a small phase. To make
both actions nearly diagonal, each basis vector should localize
in position and frequency. Can a few exceptional vectors
absorb the entire cost?

Write $Ue_j=e^{2\pi i j/d}e_j$ and $Ve_j=e_{j+1}$, with indices
taken modulo $d$. The same two matrices pose many tests.
\[
  UV=e^{2\pi i/d}VU,\qquad
  U^rV^r=e^{2\pi i r^2/d}V^rU^r .
\]
At $r=1$ the phase is nearly invisible. For $r$ near
$\sqrt{d/2}$ it is nearly a half turn. A commuting replacement
must pass every intermediate test with the \emph{same} basis.
Simply adding the resulting errors would count a bad vector
many times. We show how to separate their contributions by scale.

Nitzan and Olsen~\cite[Theorem~1.1]{no} quantify the obstruction
when the basis comes from translating and modulating a single
window. Here the vectors and their centers can be chosen
independently, subject to orthonormality. Even this freedom
cannot improve the order of the mean squared error.

\input{sections/claim}

The distinction between changing a basis and preserving one
matters. Bansil and Kachkovskiy~\cite[Theorems~1.1 and~1.2]{bk} obtain
a sharp cube-root estimate for two Hermitians with an additional
commutation constraint. We allow every eigenspace to move.
We first build more approximate eigenvectors than we need.
Removing them one by one costs a harmonic sum in squared error.
To show this cost is necessary, we test powers of the same
two matrices. The key is to charge each error at only a
bounded total weight across the scales.

The sampling step uses the projection algorithm of Tremblay,
Barthelme and Amblard~\cite[Algorithm~1]{tba}. The lower bounds use
the spin example of Hastings and Loring~\cite[Example~1.2]{hl}
and the estimates for compressed phases in Toniolo~\cite[eqs.~(11)--(17)]{ton}.

\input{sections/proof}

\section*{Contributions and review}
The author directed the research and contributed ideas that shaped the proof strategy. OpenAI coding agents developed
the arguments, compared them with prior work and wrote the paper.
A separate AI reader checked the finite matrix estimates, the
winding and spin arguments, and the torus application. No
external peer review or formal verification has taken place.

%% file: sections/claim.tex
For a \(d\) by \(d\) matrix put \(\|A\|_{2,d}^2=d^{-1}\operatorname{Tr}(A^*A)\). This is the mean squared length of the columns in any orthonormal basis.

\begin{statementblock}{Theorem}{sharp}{The worst error over all matrix sizes}

Fix \(n\ge3\). Give each of \(n\) Hermitian contractions a commuting Hermitian contraction as replacement. Over all dimensions and all input tuples with \(\max_{i,j}\|[X_i,X_j]\|_{2,d}\le\delta\), the worst optimal maximum replacement error in the same norm is of order

\[                 \sqrt{\delta\log(2/\delta)}
                 \qquad(\delta\downarrow0).\]

The same order holds for unitary inputs with commuting unitary replacements from \(n=2\) on. For two Hermitian inputs the upper bound holds and the necessity of the logarithm remains open.

\end{statementblock}

%% file: sections/proof.tex
\section{Sharp simultaneous rounding for matrices}\label{sec:1}

We begin with a weighted version. Let \(X_1,\ldots,X_n\) be Hermitian contractions and \(W\ge0\) with \(\operatorname{Tr}W^2=1\). In this section use ordinary Schatten norms. For \(0<\delta\le1\) assume

\[ \|[X_i,W]\|_2\le\delta,\qquad
 \|[X_i,X_j]W\|_2\le\delta \quad(i,j=1,\ldots,n).\]

\begin{statementblock}{Theorem}{weighted}{One basis for all weighted errors}

Put \(a=n^{3/2}\delta\). One can choose commuting Hermitian contractions \(Y_i\) and a common commuting \(W'\ge0\) satisfying both

\[ \begin{aligned}
 \|W'-W\|_2^2+\sum_i\|(Y_i-X_i)W\|_2^2
     &\le C a\log(2/\delta),\\
 \|(W')^2-W^2\|_1+\max_i\|(Y_i-X_i)W^2\|_1
     &\le C\sqrt a.
 \end{aligned} \tag{F}\]

These are ordinary Schatten norms, \(\operatorname{Tr} W^2=1\). Positive inputs retain positivity. In particular for normalized matrix trace the distance is \(O_n(\sqrt{\delta\log(2/\delta)})\) in Hilbert-Schmidt norm and \(O_n(\sqrt\delta)\) in trace norm. For the normalized case use \(W=I/\sqrt d\).

\end{statementblock}

First obtain an overcomplete family of approximate joint eigenvectors with \textbf{no} logarithm. Orthogonalize it only in the mean square sense needed. The price at remaining rank \(r\) is proportional to \(1/r\) in squared norm and \(1/\sqrt r\) in norm. Only the first sum is logarithmic.

\subsection{A variance estimate for random orthogonalization}\label{a-variance-estimate-for-random-orthogonalization}

Suppose \(B\) is an isometry out of a \(d\)-dimensional space, \(D_i\) are real diagonal operators on the target with entries in fixed intervals, \(A_i\) are Hermitian on the source and

\[ L=\sum_i\|D_i B-B A_i\|_2^2.\]

Write \(m\) for the number of operators, and suppose all intervals have length at most three. There is a random commuting tuple \(C_i\) with eigenvalues in those intervals such that for any \(0<t\le1\),

\[ \begin{aligned}
 \mathbb E\sum_i\|C_i-A_i\|_2^2
       &\le C(L\log(2/t)+mdt),\\
 \mathbb E\max_i\|C_i-A_i\|_1&\le C\sqrt{dL}.
 \end{aligned} \tag{F1}\]

Use the standard projection determinantal sampling step (\href{https://arxiv.org/pdf/1802.08471\#page=2}{Tremblay, Barthelme and Amblard, Algorithm 1}). Start with \(Q=BB^*\). At rank \(r\) choose a coordinate \(j\) with probability \(\|Qe_j\|^2/r\) and remove \(v=Qe_j/\|Qe_j\|\), replacing \(Q\) by \(Q'=Q-vv^*\). The removed vectors give an orthonormal basis of the initial range. Use \(B^*v\) as common eigenvectors with eigenvalues \(\langle v,D_i v\rangle\).

The quantity to track is \(S(Q)=\sum_i\|(I-Q)D_iQ\|_2^2\), initially at most \(L\). Write \(b(v)=\sum_i\|(I-Q)D_i v\|^2\) and \(z(v)=\sum_i\|(I-vv^*)D_i v\|^2\). Then

\[ S(Q')=S(Q)+z(v)-2b(v),\qquad
 \mathbb E_Q b(v)=S(Q)/r,\qquad
 \mathbb E_Q z(v)\le 2 S(Q)/r .\]

Indeed removal loses \(b(v)\) and gains \(\sum_i\|Q'D_i v\|^2\). The second identity follows from \(\mathbb E_Q vv^*=Q/r\). For the inequality use the sampled diagonal entries \(D_i(j,j)\) as trial centers. The resulting mean is exactly \(r^{-1}\sum_i\|[D_i,Q]\|_2^2=2S(Q)/r\). Thus the expected leakage never increases.

Consequently the expected sum of \(z(v)\) is at most \(C(L\log(2/t)+mdt)\) by using \(z(v)\le9m\) on the last \(\lfloor dt\rfloor\) steps and summing \(2L/r\) otherwise. The expected sum of \(\sqrt{z(v)}\) is at most \(C\sqrt{dL}\) by summing \(\sqrt{2L/r}\) all the way down. These bound the squared column errors and the sum of column lengths for \(D_iB-BC_i\). The trace norm is at most the latter sum by rank-one expansion. Add the original errors, using \(\|D_i B-B A_i\|_1\le\sqrt{dL}\), to get (F1). In fact the output eigenvalues may be the sampled entries \(D_i(j,j)\) themselves. Keep the same leakage argument and use the trial-center cost in place of \(z(v)\) in the column bound. It has the same conditional upper bound.

\subsection{A joint measurement at one scale}\label{a-joint-measurement-at-one-scale}

First assume \(W\) invertible. On a grid of step \(h>0\) use nonnegative functions \(f_k\) supported within \(h\) of \(kh\), with \(\sum f_k^2=1\). On the interval from \(kh\) to \((k+1)h\) use cosine and sine of the linearly increasing angle from zero to \(\pi/2\) for the two active functions. The vector of values is \(C/h\)-Lipschitz. For each operator \(H\) use the measurement operators \(F_k=f_k(H)\). Only finitely many are needed. In order measure \(\log W,X_1,\ldots,X_n\). The products \(B_r\) along all records, first operator on the right, stack to an isometry \(B\). Let \(D_i\) read the grid center of \(X_i\) from the record, clipped to its spectral interval.

For a prefix with products \(M_s\) and any matrix \(Z\),

\[ \sum_s\|[M_s,Z]\|_2^2
 \le 2\sum_{\text{slots in prefix}}\sum_k\|[F_k,Z]\|_2^2 .\]

Indeed each map \(E(Z)=\sum F_k Z F_k\) is a positive self-adjoint contraction on Hilbert-Schmidt space, as seen in an eigenbasis. Their reverse composition gives \(\sum_s M_s^* Z M_s\). For successive \(Z_j=E_j Z_{j-1}\) starting at \(Z\), the sum of \(\|(I-E_j)^{1/2}Z_{j-1}\|_2^2\) is at most \(\|Z\|_2^2-\|Z_{\rm last}\|_2^2\). Pair the telescoping sum with \(Z\) and apply Cauchy-Schwarz with the other factors \((I-E_j)^{1/2}Z\), to obtain the comparison. Both sums of squared commutators are twice the corresponding real pairing against identity minus the map.

For \(Z=W,X_i W\) each slot on the right costs at most \(C\delta^2/h^2\). For \(X_j\) use the vector Lipschitz estimate entrywise and \(\|[X_j,Z]\|_2\le2\delta\). For \(\log W\) use

\[ q\|f(\log p)-f(\log q)\|_{\ell^2}\le C|p-q|/h
 \quad(p,q>0,\ h\le1),\]

by splitting at \(p/q=1/2,2\). Thus in the prefix before \(X_i\) the array \(M_s X_i W-X_i M_s W\) costs \(O(\sqrt n\,\delta/h)\) in square-sum norm, by comparing both terms to \(X_i W M_s\). Reading the current grid center costs at most \(h\) more, and subsequent slots act isometrically. Choosing \(h=n^{1/4}\sqrt\delta\) gives

\[ \sum_i\|(D_i B-B X_i)W\|_2^2
       \le C(nh^2+n^2\delta^2/h^2)=O(a).                       \tag{F2}\]

If \(h>1\), (F) follows directly with \(Y_i=0,W'=W\). For normalized trace one may omit \(\log W\) entirely and use (F1) on the full space with \(t=\delta\).

\textbf{Sampling without enumerating records.} For the tracial matrix algorithm let \(R\) be the remaining projection on the source, so \(Q=BRB^*\). To choose one coordinate \((r,j)\) at rank \(k\), start with \(R/k\), perform the successive grid measurements, and measure the final coordinate basis. The probability is \(\langle e_j,B_r R B_r^*e_j\rangle/k\), exactly the required law. Remove the normalized vector \(R B_r^* e_j\) from \(R\) and use the recorded centers. Each spectral measurement has at most \(2d\) nonzero outcomes. Given spectral data, exact arithmetic and exact categorical sampling, this uses polynomially many matrix operations in \(n,d\) over all \(d\) removals. Markov\textquotesingle s inequality gives constant success probability for a constant multiple of the bounds. This does not analyze bit precision near vanishing probabilities.

\subsection{Keeping the same state for every row}\label{keeping-the-same-state-for-every-row}

Partition the spectrum of \(\log W\) into unit intervals with one uniform random shift, writing \(P_j\) for the projections and \(s_j\) for the exponentials of the lower endpoints. With \(X_i^0=\sum P_j X_i P_j\) choose a shift such that

\[ \sum_i\|(X_i-X_i^0)W\|_2^2\le C n\delta.\]

The separation probability of \(p,q\) in the spectrum of \(W\) is at most \(\min(1,|\log(p/q)|)\le C|p-q|/q\). Multiply by \(q^2|(X_i)_{pq}|^2\) and sum by Cauchy-Schwarz.

On each block use (F1) with \(B\) restricted to that block, targets \(X_i^0\) and one extra target \(W/s_j\) on the block. For the latter read the exponential of the \textbf{first} grid center divided by \(s_j\), clipped to \([1,e]\). This costs at most \(C h\) in operator norm on the block by support of the first measurement and isometry of the rest. With \(d_j=\operatorname{rank}P_j\) and \(L_j\) the corresponding error, (F2) and \(s_jP_j\le WP_j\le e s_jP_j\) imply

\[ \sum_j s_j^2 d_j\le1,\quad \sum_j s_j^2 L_j\le C a .\]

This uses the full measurement before restriction. Replacing the commutators by those of the compressed inputs could lose a power.

Assemble \(Y_i\) and multiply the extra output on each block by \(s_j\) to get \(W'\). Use (F1) with \(t=\delta\). Each squared error in (F) costs at most a constant times its block error weighted by \(s_j^2\), plus the original pinching cost. The same weights control trace errors because on each block \(\|W\|,\|W'\|\le e s_j\). For the squares expand their difference into two products. For the removed off-block part use \(\|(X_i-X_i^0)W^2\|_1\le\|(X_i-X_i^0)W\|_2\). Now \(\sum_j s_j^2\sqrt{d_jL_j}\le C\sqrt a\). The estimates in expectation hold together for some realization up to a constant by adding the two normalized costs. Approximation by invertible weights and compactness give the general case.

\subsection{Unitary inputs}\label{unitary-inputs}

Use real and imaginary parts. Taking an adjoint of a unitary preserves the commutator norm, so the Hermitian inputs meet the same bound. Recombine the commuting outputs in their joint basis. Round each diagonal entry to a nearest phase. This costs at most the existing error, since nearest phases minimize Hilbert-Schmidt distance to the diagonal matrix even over all unitary matrices. Expand the square and bound the modulus of each diagonal entry of a unitary by one.

\section{What one turn costs in Hilbert-Schmidt norm}\label{sec:2}

\textbf{Unitary lower bound.} In this section \(\tau\) is normalized matrix trace, \(\|A\|_2^2=\tau(A^*A)\) and \(\|A\|_1=\tau(|A|)\). For unitaries \(U,V\) put

\[ K=UVU^*V^*,\quad \delta=\|K-I\|_2,\quad h=|\tau(K-I)|.\]

If \(\delta>0\), every commuting unitary pair \(X,Y\) satisfies

\[ E=\|U-X\|_2^2+\|V-Y\|_2^2
 \ \ge\ c h\log(2+h/\delta^2).                                \tag{W}\]

The same bound holds up to constants with \(h\) replaced by \(\delta^2+|k|/d\), where \(2\pi k\) is the sum of the arguments in \((-\pi,\pi]\) of the eigenvalues of \(K\). Indeed \(\det K=1\), \(-\Re\tau(K-I)=\delta^2/2\) and \(|t-\sin t|\le C|e^{it}-1|^2\) there. This integer is used just as a spectral sum, with no small operator-norm hypothesis.

For the clock \(Ue_j=e^{2\pi i j/d}e_j\) and cyclic shift \(Ve_j=e_{j+1}\) in \textbf{every} dimension \(d\ge2\) this gives the sharp order \(\inf E\asymp (\log d)/d\). A square-root bound without a logarithm thus fails even for a pair of unitaries. The obstruction is visible at every dyadic power up to a cutoff. The difficulty is to prove that the same approximation error cannot pay for all those powers.

\subsection{The cost of nearby entries}\label{the-cost-of-nearby-entries}

Work in a joint eigenbasis of \(X,Y\) with eigenvalues \(x_j,y_j\). Measure circle distances \(|x-x'|_{\mathbb T}\) in turns, equivalent up to constants to chord length. Write \(r_{jk}\) for the larger of the two coordinate distances. For dyadic \(p=1,2,4,\ldots\) let

\[ H_p(j,k)=(1-2p|x_j-x_k|_{\mathbb T})_+
           (1-2p|y_j-y_k|_{\mathbb T})_+,\quad w_p=H_p-H_{2p}.\]

Entrywise multiplication by \(H_p\) contracts operator norm. It averages pinching to a randomly translated square grid with \(2p\) cells per coordinate. Hence \(w_p\) has multiplier norm at most two. It vanishes for \(r_{jk}\ge 1/(2p)\) and on the diagonal, is nonnegative and dominates \(c p r_{jk}\) for \(r_{jk}<1/(8p)\). Also \(\sum_p w_p\le1\) entrywise by telescoping.

We claim the following estimate, with no condition on \(V\),

\[ \sum_p\frac{1}{d p^2}\sum_{jk}w_p(j,k)|(U^p)_{jk}|^2
 \le C\|U-X\|_2^2.                                             \tag{W1}\]

Write \(U=F\operatorname{diag}(\lambda_a)F^*\) with \(F\) unitary, \(t_{ja}=|\lambda_a-x_j|_{\mathbb T}\), so \(d^{-1}\sum t_{ja}^2 |F_{ja}|^2\asymp\|U-X\|_2^2\). In the mixed bases (multiply on the right by \(F\)), expand

\[ U^p=X^p+p X^{p-1}(U-X)+R_p+T_p .\]

For \(pt_{ja}\le2\) put the entire Taylor remainder into \(R_p F\). It is bounded by \(C p^2t_{ja}^2 |F_{ja}|\) by the geometric sum. For \(pt_{ja}>2\) put \((\lambda_a^p-x_j^p)F_{ja}\) into \(R_pF\) and \(-p x_j^{p-1}(\lambda_a-x_j)F_{ja}\) into \(T_p F\). Thus \(\sum_p p^{-2}\|R_p\|_2^2\le C\|U-X\|_2^2\) by two geometric sums.

Test the expansion against \(M_p=w_p\circ U^p\) in normalized Hilbert-Schmidt inner product, with \(\circ\) entrywise product. The \(X^p\) term vanishes. Cauchy-Schwarz with weights \(w_p/p^2\) on entries bounds the linear and \(R_p\) terms together, summed over \(p\), by the square root of the left side of (W1) times \(C\|U-X\|_2\). Here the linear term uses \(\sum_p w_p\le1\).

For \(T_p\), group its mixed entries in shells \(s<t_{ja}\le2s\) for dyadic \(s\ge 2/p\). When multiplying this shell by \(F^*\) to return to the joint basis, keep only \(F_{ka}\) with \(s/2<t_{ka}<3s\). This leaves its pairing with \(M_p\) unchanged by the support of \(w_p\). The resulting product has normalized trace norm bounded by

\[ C p s\, d^{-1}\sum_{s/2<t_{ja}<3s}|F_{ja}|^2\]

by Hilbert-Schmidt Cauchy-Schwarz. Since \(\|M_p\|\le2\), multiply by \(p^{-2}\) and sum first in \(p\ge2/s\), giving \(O(s^2)\) in place of \(Cps\). Bounded overlap gives \(C\|U-X\|_2^2\) in total. This proves (W1), first for finite sums, then by monotonicity. The trace norm in this step avoids charging the linear Taylor term at every finer resolution.

\subsection{The cost of distant entries}\label{the-cost-of-distant-entries}

For \(A=U\) or \(V\) and any dyadic cutoff \(P\) we have

\[ \sum_{p\le P}\frac{1}{d p^2}
    \sum_{r_{jk}\ge1/(8p)} |(A^p)_{jk}|^2
 \le C(E+P^2\delta^2).                                         \tag{W2}\]

First treat distance in the \(x\) coordinate. In \(A^p=F(F^*A^p F)F^*\) restrict \(F\) on both sides to pairs \((x_j,\lambda_a)\) lying in the same or neighboring cells of a circle grid with \(256p\) cells. This truncation has operator norm at most three, by summing three block diagonals. The squared Hilbert-Schmidt cost is at most \(C d^{-1}\sum_{t_{ja}\ge1/(256p)} |F_{ja}|^2\) by telescoping. Summed with \(p^{-2}\) this costs \(O(\|U-X\|_2^2)\).

Between the two truncated factors, only entries with \(|\lambda_a-\lambda_b|_{\mathbb T}\ge1/(16p)\) can contribute to the indicated distant pairs. Their squared norm is at most \(C p^2\|[U,A^p]\|_2^2\le C p^4\delta^2\). The two outer operator norms are bounded, so the weighted sum costs at most \(C P^2\delta^2\). Repeat in the \(y\) coordinate with \(V,Y\). This proves (W2).

\subsection{Adding the scales}\label{adding-the-scales}

Let \(D_p=X^{-p}Y^{-p}\). Expanding by entries gives

\[ \tau([U^p,V^p]D_p)
 =d^{-1}\sum_{jk}((D_p)_{jj}-(D_p)_{kk})(U^p)_{jk}(V^p)_{kj}.\]

For \(r_{jk}<1/(8p)\) the diagonal difference costs at most \(Cw_p(j,k)\). Elsewhere use two. Applying (W1) for both coordinates and (W2), with \(2|ab|\le |a|^2+|b|^2\), gives

\[ \sum_{p\le P} p^{-2}|\tau([U^p,V^p]D_p)|\le C(E+P^2\delta^2).\]

Replacing \(D_p\) by \(U^{-p}V^{-p}\) costs at most \(C p^3\delta\sqrt E\) before weighting, by telescoping both the commutator and the inverse powers. The resulting trace is \(\tau(U^p V^p U^{-p} V^{-p}-I)\). The group commutator is a product of \(p^2\) unitary conjugates of \(K\) by successively swapping adjacent letters \(UV=K VU\). Its trace minus one differs from \(p^2\tau(K-I)\) by at most \(C p^4\delta^2\). Indeed the prefix of \(m\) factors differs from identity by at most \(m\delta\) in normalized Hilbert-Schmidt norm, so the next increment differs in trace from \(\tau(K-I)\) by at most \(m\delta^2\).

Summing and absorbing \(P\delta\sqrt E\) gives \((1+\log_2 P)h\le C(E+P^2\delta^2)\). Take \(P\) the largest dyadic at most \(\sqrt{h}/\delta\) when the ratio is large. The additive \(O(h)\) can then be absorbed on the left. For bounded ratios use \(\delta\le 2\sqrt{2E}\) directly. This proves (W).

\subsection{A finite uncertainty principle without a lattice assumption}\label{a-finite-uncertainty-principle-without-a-lattice-assumption}

For the clock and shift, \(h=\delta=|e^{2\pi i/d}-1|\). A commuting unitary pair is exactly a choice of orthonormal basis \(f_j\) and two phase centers per vector. In position and unitary discrete Fourier coordinates, (W) says that for \textbf{any} such basis and arbitrary real centers \(a_j,b_j\) modulo \(d\),

\[ \frac1d\sum_{j,t}
 \left( |t-a_j|_d^2 |f_j(t)|^2+
        |t-b_j|_d^2 |\widehat f_j(t)|^2\right)
 \ \ge\ c d\log d ,\]

where \(|\cdot|_d\) is shortest cyclic distance. Indeed squared phase differences are comparable to squared cyclic distances divided by \(d^2\), with the Fourier sign absorbed in the centers. The lower bound also holds multiplied by the lower Riesz bound \(A\) for a basis matrix \(G\) with \(G^*G\ge A I\). Pass to its unitary polar factor \(Q\). If \(B=Q_1 H_1,C=Q_2 H_2\) with \(H_i\ge\sqrt A I\), then \(\Re\tau((Q_1-Q_2)^*(B-C))\ge\sqrt A\|Q_1-Q_2\|_2^2\) by expansion. Apply this to \(UG,G\operatorname{diag}(x_j)\) and likewise for \(V\).

For \(d=N^2\) the matching upper bound is already supplied by \href{https://arxiv.org/pdf/1707.06449\#page=2}{Nitzan and Olsen, (4)-(6) and Theorem 1.1}. They optimize over square-lattice Gabor orthonormal bases. On rescaling their window to Euclidean norm one, their two squared differences sum to \(d(\|(V-I)f\|^2+\|(U-I)f\|^2)\) including the factor \(N^2\) in (6). All translates and modulates have the same cost after recentering. Their lower bound imposes the Gabor structure. Here even unrelated vectors with unrelated centers pay this order on average.

For general \(d\) split off the first \(N^2\) sites with \(N=\lfloor\sqrt d\rfloor\). Replacing the cyclic shift by the two cyclic shifts costs \(O(1/d)\) in squared normalized norm. Replace the clock by the \(N^2\) clock and identity on the remainder at operator-norm cost \(O(d^{-1/2})\). The remainder now commutes. This proves the upper bound in every dimension, adjusting the absolute constant for small \(d\).

\section{Three Hermitian matrices already force the logarithm}\label{sec:3}

\textbf{Spin lower bound.} For Hermitian contractions \(A,B,C\) let \(\epsilon>0\) be their largest pairwise commutator norm in normalized Hilbert-Schmidt norm, and \(h=|\tau([A,B]C)|\). The sum \(E\) of squared normalized errors of any commuting Hermitian approximants \(A',B',C'\) satisfies

\[                 E\ge c h\log(2+h/\epsilon^2).                 \tag{S}\]

Clip the approximants to contractions first, which can only decrease errors by inspecting their joint diagonal. Set \(U=e^{i A}, V=e^{i B}, X=e^{i A'},Y=e^{i B'}\). The two approximation errors do not increase and the unitary commutator costs at most \(\epsilon\), by differentiating exponentials. In the proof of (W) use \(D_p=X^{-p}Y^{-p} C'\) instead. To control the extra diagonal differences \(|C'_{jj}-C'_{kk}|\), replace the square grid in (W1) by a box grid with one additional coordinate \(C'_{jj}/4\) and include this distance in \(r_{jk}\). The proof of (W1) is unchanged since it only needs nearness of the original coordinate on the support. In (W2) the extra coordinate uses the spectral basis of \(C\) and the ordinary line grid for \(C/4,C'/4\), since \(\|[C,U^p]\|_2,\|[C,V^p]\|_2\le p\epsilon\). Thus the same bound \(O(E+P^2\epsilon^2)\) holds for the weighted trace sum. Replacing \(D_p\) by \(U^{-p}V^{-p}C\) again costs \(O(p^3\epsilon\sqrt E)\) before weighting.

For the remaining trace, integrate

\[ [U^p,V^p]=-\int_0^p\int_0^p
 e^{itA} e^{isB}[A,B] e^{i(p-s)B}e^{i(p-t)A}\,ds\,dt .\]

In its pairing with \(U^{-p}V^{-p}C\), cycle \([A,B]\) to the front. The remaining product differs from \(C\) by at most \(O(p^2\epsilon)\) in normalized Hilbert-Schmidt norm. Move \(C\) to the end at cost \(O(p\epsilon)\) and swap exponentials of \(A,B\) at cost at most \(p^2\epsilon\) each until they cancel. Thus the trace differs from \(-p^2\tau([A,B]C)\) by \(O(p^4\epsilon^2)\). Summing as before proves (S).

For spin \(s\) in dimension \(2s+1\), divide the three spin matrices by \(R=\sqrt{s(s+1)}\), as in \href{https://arxiv.org/pdf/0910.5490\#page=3}{Hastings and Loring, Example 1.2}. Then \([A,B]=iC/R\) cyclically and \(\tau(C^2)=1/3\) by the sum of squares identity and rotational symmetry. Hence \(\epsilon=1/(\sqrt3 R)\) and \(h=1/(3R)\). Together (S) and (F) give \(\inf E\asymp \log(2s)/s\) as \(s\to\infty\). The older operator-norm obstruction alone gives only order \(1/s\) for squared normalized error. In particular the worst-case Hilbert-Schmidt modulus for any fixed number of Hermitian contractions \textbf{at least three} is exactly of order \(\sqrt{\delta\log(2/\delta)}\) as \(\delta\downarrow0\), choosing \(s\) of order \(1/\delta\). For unitary tuples the clock and shift give this conclusion starting at two. For two Hermitians the necessity of a logarithm stays open.

\subsection{Approaching the endpoint from below}\label{approaching-the-endpoint-from-below}

For fixed \(n\ge3\), let \(M_p(\delta)\) be the least universal error in maximum normalized Schatten \(p\)-norm for commuting Hermitian contraction approximants, keeping the commutator hypothesis in normalized Hilbert-Schmidt norm. For \(1\le p<2\) and \(0<\delta\le1\) the sharp estimate is

\[ M_p(\delta)\asymp_n
   \sqrt\delta\min\{\log(2/\delta),(2-p)^{-1}\}^{1/p}.\]

Indeed the matrix frame argument with normalized trace gives \(L/d=O_n(\delta)\). The sum of the \(p\)th powers of singular values is at most the sum of the \(p\)th powers of column lengths in any orthonormal basis, by scalar concavity applied to the diagonal of the Gram matrix. Thus in (F1) use \(\mathbb E z(v)^{p/2}\le (2L/r)^{p/2}\). Sum over ranks and divide by \(d\) to obtain \(O_n(\delta^{p/2}/(2-p))\). Alternatively use the Hilbert-Schmidt bound directly.

For the reverse inequality let \(m\) be the displayed minimum. When \(m\) is large choose a spin with commutator size \(\epsilon\asymp e^{-m/2}\ge\delta\) and multiply the triple by \(\sqrt{\delta/\epsilon}\). Before scaling, the optimal normalized \(p\)th power error is at least \(c\epsilon\log(1/\epsilon)\) by (S) and the operator bound two on each difference. Allowing unbounded commuting Hermitian approximants changes this by at most a constant factor: replace each by the diagonal of its input in their joint basis, using contractivity of pinching and the triangle inequality. Thus after scaling the lower bound is \(c\delta^{p/2}m\), since \(\epsilon^{1-p/2}\) stays bounded below. For bounded \(m\) the scaled Pauli pair suffices. Indeed the two noncommuting Pauli matrices have strictly positive distance to the closed commuting locus in dimension two. Scaling both by \(\sqrt{\delta/2}\) preserves this lower bound up to that factor. In particular the constants of the logarithm-free estimates necessarily diverge as \(p\) tends to two.

\section{Finite tori and arbitrary Wannier bases}\label{sec:4}

\textbf{Localization.} On a square lattice torus of side \(L\) with internal orbitals, write \(Z_1,Z_2\) for multiplication by the coordinate phases \(e^{2\pi i x_i/L}\). Let \(P\) be a projection of rank \(d\asymp L^2\) satisfying \(\|[P,Z_i]\|\le C/L\) in operator norm. For sufficiently large \(L\) take the unitary polar factors \(U,V\) of the two compressed phases on \(\operatorname{ran}P\). Suppose their integer \(k\) in (W) is nonzero. Then

\[ \inf_{(f_j),(a_j)} \frac1d\sum_{j=1}^d\sum_x
       \operatorname{dist}_L(x,a_j)^2\,\|f_j(x)\|^2
           \ \asymp\ \log L .                                  \tag{T}\]

Here \((f_j)\) is \textbf{any} orthonormal basis of that range, the centers are arbitrary torus points and distance is Euclidean with cyclic differences. The constants depend only on \(C\) and the rank comparison. No translation relation between vectors or periodicity of a smaller cell is assumed.

Indeed the squared singular values of the compressions differ from one by \(O(L^{-2})\) since the lost orthogonal component has norm \(O(1/L)\). Their distance to their polar factors in operator norm is therefore \(O(L^{-2})\). The commutator of the compressions is the difference of the two products \(P Z_i (I-P) Z_j P\) up to sign, so \(\delta=O(L^{-2})\). As \(|k|\ge1\), (W) forces squared normalized error at least \(c L^{-2}\log L\). The upper bound of the same order follows from (F) on real and imaginary parts, then nearest phases as in the unitary upper bound. For any trial basis use the phases of the two center coordinates as joint eigenvalues. Passing from the polar factors back to the original phase multiplications changes the root mean square error by at most \(O(1/L)\). Cyclic distance is comparable to \(L\) times chord length, which proves (T).

For an explicit example use even \(L\ge4\) and two orbitals. Take the Fourier convention making \(Z_1,Z_2\) forward shifts in the two momenta \(u,v=0,\ldots,L-1\). At each site project to the ray of the following vector, with \(\omega=e^{2\pi i/L}\),

\[ g_{uv}=
 \begin{cases}
 (\cos(\pi u/L),\,\omega^v\sin(\pi u/L)) & u\le L/2,\\
 (-\cos(\pi u/L),\,\sin(\pi u/L)) & u>L/2 .
 \end{cases}\]

The rays change by \(O(1/L)\) across each edge, including the seam, so the hypothesis on \(P\) holds. The polar factors are weighted shifts with weights the phases of the overlaps \(\langle g_{\rm next},g_{\rm current}\rangle\). The horizontal weight is one except across \(u=L/2\) to \(L/2+1\), where it is \(\omega^v\). The vertical weight is \(e^{i\theta_u}\) with

\[ \theta_u=\arg(\cos^2(\pi u/L)+\omega^{-1}\sin^2(\pi u/L))\]

on the first half, and zero afterwards. Comparing \(UV\) to \(VU\) starting at \((u,v)\) gives phase \(\theta_u-\theta_{u+1}\) off the seam and zero on the seam, since \(\theta_{L/2}=-2\pi/L\) cancels the horizontal phase change. Summing these principal arguments gives \(2\pi\) over all \(L\) rows, so \(k=1\).

Compare the compressed phase construction in \href{https://arxiv.org/pdf/1708.05916\#page=4}{Toniolo, equations (11)-(17)} and the distinction between exponential and second-moment localization in \href{https://arxiv.org/pdf/0910.5490\#page=23}{Hastings and Loring, Definitions 5.2-5.4}. Here the lower bound holds even for \textbf{mean} squared spread. The upper bound permits exceptional vectors with larger spread. We assume the finite-volume index directly and make no thermodynamic or infinite-volume assertion.

%% file: main.bbl
\begin{thebibliography}{TBA18}

\bibitem[BK26]{bk}
Mohit Bansil and Ilya Kachkovskiy.
\newblock On almost commuting matrices with respect to the normalized {Hilbert--Schmidt} norm, 2026.
\newblock URL: \url{https://arxiv.org/abs/2608.31000}.

\bibitem[HL09]{hl}
M.~B. Hastings and T.~A. Loring.
\newblock Almost commuting matrices, localized {Wannier} functions, and the quantum {Hall} effect, 2009.
\newblock URL: \url{https://arxiv.org/abs/0910.5490}.

\bibitem[NO17]{no}
Shahaf Nitzan and Jan-Fredrik Olsen.
\newblock {Balian--Low} type theorems in finite dimensions, 2017.
\newblock URL: \url{https://arxiv.org/abs/1707.06449}.

\bibitem[TBA18]{tba}
Nicolas Tremblay, Simon Barthelme, and Pierre-Olivier Amblard.
\newblock Optimized algorithms to sample determinantal point processes, 2018.
\newblock URL: \url{https://arxiv.org/abs/1802.08471}.

\bibitem[Ton17]{ton}
Daniele Toniolo.
\newblock Time-dependent topological systems: A study of the {Bott} index, 2017.
\newblock URL: \url{https://arxiv.org/abs/1708.05916}.

\end{thebibliography}
